\RequirePackage{fix-cm}
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb}

\usepackage[scaled=.93]{helvet}
\usepackage{microtype}
\usepackage[left=25.5mm,right=25.5mm,top=24.5mm,bottom=24mm,headheight=22pt,headsep=18pt,footskip=31pt]{geometry}
\usepackage{booktabs,array,tabularx,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182638}
\definecolor{blue}{HTML}{344C86}
\definecolor{accent}{HTML}{803352}
\definecolor{slate}{HTML}{46596A}
\definecolor{rulecol}{HTML}{ADBBC6}
\definecolor{wash}{HTML}{F1F2F9}
\hypersetup{colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue,
pdftitle={Relative Existence Mechanisms of Mathematical Objects: From Existence Tests to Natural Constructions and Memory},pdfauthor={Yangcheng Li},
pdfsubject={A research survey of the monograph, v3.209},
pdfkeywords={existence spectra, natural transformations, canonical dimension, conics, field extensions, reversible dynamics},
pdfdisplaydoctitle=true,bookmarksopen=true,pdfstartview=FitH}
\newcommand{\site}{https://liyc-math.github.io/existence/v3-209/}
\newcommand{\ed}{https://liyc-math.github.io/existence/r000001-b1674e477ab2}
\newcommand{\vol}[3]{\href{\ed/volume-#1.pdf\#page=#2}{#3}}
\newcommand{\ov}[2]{\href{\ed/overview.pdf\#page=#1}{#2}}
\newcommand{\gd}[2]{\href{\ed/guide.pdf\#page=#1}{#2}}
\makeatletter
\renewcommand{\@biblabel}[1]{\sffamily\bfseries\color{accent}[#1]}
\makeatother
\newcommand{\pg}[2]{\hyperlink{sec-#1}{#2}}
\newcommand{\atp}[1]{\pg{#1}{p.~\pageref*{p-#1}}}
\newcommand{\smalltype}{\sffamily\fontsize{9.4}{11.9}\selectfont}
\newcommand{\caps}[1]{{\sffamily\bfseries\fontsize{9}{11}\selectfont\textls[82]{#1}}}
\newcommand{\head}[3]{\clearpage\pdfbookmark[0]{#2}{#1}\hypertarget{sec-#1}{}\label{p-#1}%
 {\color{accent}\caps{#3}\par}\vspace{2pt}%
 {\color{ink}\fontsize{20.4}{23.9}\selectfont\bfseries #2\par}\vspace{3pt}}
\newcommand{\sub}[1]{\par\addvspace{9pt}{\sffamily\bfseries\fontsize{12.9}{15.5}\selectfont\color{blue}#1\par}\nobreak\vspace{-1pt}}
\newcommand{\foot}[1]{\par\vfill\noindent{\color{rulecol}\rule{\linewidth}{.5pt}}\par\nobreak\vspace{-2.8pt}{\smalltype\color{slate}#1\par}}
\newcommand{\key}[1]{\par\addvspace{6pt}\begingroup\setlength{\fboxsep}{9pt}
\noindent\colorbox{wash}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{ink}\fontsize{11.1}{14.5}\selectfont #1}}\par\endgroup\addvspace{6pt}}
\newcommand{\sep}{\enspace{\color{rulecol}\textbar}\enspace}

\newcommand{\smalltab}{\smalltype\renewcommand{\arraystretch}{1.2}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecol}\leaders\hrule height .48pt\hfill}}
\AtBeginDocument{\color{ink}\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{4pt}}
\title{Relative Existence Mechanisms of Mathematical Objects: From Existence Tests to Natural Constructions and Memory}
\author{Yangcheng Li}
\date{2 January 2027}
\renewenvironment{abstract}{\par\noindent\textbf{Abstract.}\enspace\ignorespaces}{\par}
\begin{document}
\pdfbookmark[0]{Relative Existence Mechanisms}{start}
{\fontsize{25.6}{28.4}\selectfont\bfseries Relative Existence Mechanisms\\of Mathematical Objects\par}
{\sffamily\bfseries\fontsize{14}{17}\selectfont\color{blue}From Existence Tests to Natural Constructions and Memory\par}
\vspace{2pt}
{\sffamily\bfseries\fontsize{12.3}{14.6}\selectfont Yangcheng Li\par}
\vspace{-4.5pt}
{\sffamily\fontsize{10}{12}\selectfont\color{slate}School of Mathematical Sciences, South China Normal University\enspace$\cdot$\enspace\href{mailto:liyc@m.scnu.edu.cn}{liyc@m.scnu.edu.cn}\par}
\vspace{3pt}

\begin{abstract}
A field containing square roots of $2$ and $3$ also contains a square root of $6$. Can we choose one compatibly with field embeddings if only the two existence statements are recorded? This survey of \emph{Relative Existence Mechanisms of Mathematical Objects} examines what can be constructed from a record of existence. For schemes of finite type, inclusion of point spectra over all field extensions yields a construction by finitely many morphisms on strata, provided the input point is given. A product of conics shows why a global morphism may fail to exist. In families of surfaces, tests on generic conics recover an addition law or an affine ternary operation. We characterize equality in a bound on fixed lists of hyperplane tests for these families. Finally we ask when a system can supply its own records. In a finite reversible model, remembering $m$ uses requires a multiple of $6^m$ states at which a new request can begin, although there are only $4^m$ possible histories.
\end{abstract}

\sub{A product with no preferred sign}
Suppose a field containing $\mathbb Q$ admits a square root of $2$ and one of $3$. It admits a square root of $6$. To prove this, take one root of each number and multiply. If the two roots are supplied, the proof itself tells us what to return.

Now retain only two affirmative answers. The field still contains a root of $6$, but its symmetries may interchange the two roots while preserving everything we were told. This elementary obstruction persists even if the rule may inspect the field.

\key{Exactly how much can we forget while preserving the ability to act? To answer, specify which environments are allowed, what a record retains and which changes of environment a construction must respect.}

{\smalltype\color{slate}\textbf{Keywords}\enspace Existence spectra, natural transformations, canonical dimension, conics, reversible dynamics.}

\foot{\textbf{Research survey}\enspace Based on the \href{\site}{twelve-volume research edition 3.209} \cite{E}. The \pg{map}{reading paths} explain the questions. The \pg{atlas}{source guide} links directly to the volumes.}

\fontsize{11.65}{14.45}\selectfont
\head{map}{What kind of existence is at issue?}{01\quad THE RESEARCH PROGRAM}
An existence proof often proceeds by temporarily choosing a witness. The conclusion can be independent of that choice even when the constructed object depends on it. For a theorem asserting nonemptiness this causes no difficulty. For a rule that must work on the actual recorded input, the dependence can make the proposed construction impossible.

The project follows this distinction in two directions. In geometry we can enlarge the class of fields and see how much of an object its points reveal. In a system with internal memory we can restrict the objects that can be supplied at the next step. A history that an external observer can describe may be absent inside the system.

The same question recurs in both settings. If two inputs leave identical records, which later actions must still be possible for both? For roots, field automorphisms constrain the choice. For a machine, identical future inputs constrain which pasts can occupy the same state.

\sub{Four questions and their tests}
\begingroup\smalltab
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.249\linewidth}YY@{}}
\toprule
\textbf{Task}&\textbf{What is retained?}&\textbf{Decisive comparison}\\\midrule
\pg{roots}{Choose a witness}, pp.~3--5&An input, its symmetry class or a positive answer&Which outputs remain fixed when the record is fixed?\\
\pg{pieces}{Construct a point}, pp.~6--8&A point in each test field, with transport by embeddings&Compare a rule on strata with a morphism defined everywhere.\\
\pg{arcs}{Recognize an object}, pp.~9--16&Arcs, splitting fields, degrees or local lengths&Which distinctions survive the choice of probes?\\
\pg{history}{Supply a record}, pp.~17--21&Finite histories, local instructions and resident states&Can the record be realized, used and made available again?\\
\bottomrule
\end{tabularx}\par\endgroup

\sub{Which arguments come from the book?}
Theorem numbers refer to the collected edition. We derive a further result on \atp{missing} for the conic families of M57 and M90. It characterizes the equality case of a fixed-list bound by the questions that are missing from a menu. The numerical example on \atp{compare} contrasts this with the value of feedback.

The last three pages give \pg{problems}{questions left open}, a \pg{atlas}{volume guide} and \pg{reading}{references}. The examples are meant to be read without the collected text.

\foot{\textbf{Notation}\enspace M designates the main sequence of \cite{E} and S its supplement. Thus M6.1 and S6.1 have different sources. The \gd{27}{guide, pp.~27--38}, states the limits of the results and the research questions.}

\head{roots}{Four witnesses, two classes, one record}{02\quad CHOOSING A ROOT}
For a field $F/\mathbb Q$ let
\[
 P(F)=\{(x,y)\in F^2:x^2=2,\ y^2=3\},
 \qquad B_a(F)=\{z\in F:z^2=a\}.
\]
A rule on pairs that returns a member of $B_6(F)$ is natural if applying any $\mathbb Q$-embedding to the input and then using the rule gives the image of the original output. Multiplication works. Reversing both signs keeps the product, so we can erase one distinction.

\begin{center}
\begin{tikzpicture}[x=1cm,y=.75cm, every node/.style={font=\small}]
\foreach \i/\a/\b in {0/+/+,1/-/-,2/+/- ,3/-/+}{
\node (x\i) at (0,-\i){$(\a x,\b y)$};}
\node[fill=wash,rounded corners=2pt,inner sep=5pt] (p) at (4,-.5){$xy$};
\node[fill=wash,rounded corners=2pt,inner sep=5pt] (q) at (4,-2.5){$-xy$};
\node[draw=accent,rounded corners=2pt,inner sep=7pt] (r) at (8.5,-1.5){both exist};
\foreach \i/\j in {0/p,1/p,2/q,3/q}{\draw[blue,-Stealth] (x\i.east)--(\j.west);}
\foreach \i in {p,q}{\draw[slate,-Stealth](\i.east)--(r.west);}
\end{tikzpicture}
\end{center}
If $P(F)\ne\varnothing$, the middle quotient is naturally in bijection with $B_6(F)$. This restriction on $F$ is essential. The field $\mathbb Q(\sqrt6)$ has the target but cannot contain the degree-four field $\mathbb Q(\sqrt2,\sqrt3)$.

\sub{What cannot be recovered}
In $L=\mathbb Q(\sqrt2,\sqrt3)$ the two signs change independently. Indeed $2,3,6$ are nonsquares in $\mathbb Q$ and $\sqrt3\notin\mathbb Q(\sqrt2)$. The simultaneous change fixes either middle record but moves both possible roots of $2$. A compatible rule cannot recover such a root from the quotient. Flipping the first sign alone fixes the final existence record and moves both roots of $6$.

\key{The obstruction is already present over one field. Any rule natural on all fields must in particular respect each automorphism of $L$ that preserves its observed input.}

\foot{\textbf{Inputs}\enspace \gd{4}{M1, opening question}, \ov{2}{overview, p.~2} and \vol{01}{9}{M60.2}. On a field without a pair the observation has no input, so the choice rule imposes no output there.}

\head{natural}{When do compatible choices exist?}{03\quad DESCENT AND PREPARATION}
For each environment $c$ let $P(c)$ be the set of supplied witnesses and let $q_c:P(c)\twoheadrightarrow D(c)$ be the recorded information. Allowed changes $u:c\to d$ transport witnesses, records and outputs compatibly. Write $L(c,r)$ for the admissible outputs at record $r$, and suppose transport $B(u)$ preserves admissibility.

\sub{A given construction and an unknown construction}
A specified natural map $f:P\to B$ descends to records exactly when $f_c$ is constant on each fiber of $q_c$. Lifting a record defines the value, constancy makes it independent of the lift, and naturality follows by transporting that lift. One must still check admissibility.

Failure of this test for $f$ leaves the possibility of a different rule. The full question asks for a simultaneous solution to
\[
 y_{c,r}\in L(c,r),\qquad B(u)y_{c,r}=y_{d,D(u)r}.
\]
These are the equations for the limit in \vol{01}{10}{M60.3}. On a small diagram with finite admissible sets, a failure has a finite certificate. If none is empty, give each its discrete topology. The product is compact and every arrow equation defines a closed set. The finite intersection property proves the assertion.

\sub{An exact symmetry test}
For a finite group acting on records and outputs with $L(gr)=gL(r)$, a compatible choice exists exactly when each orbit representative $r$ admits an output in $L(r)$ fixed by its stabilizer. Necessity follows by applying equivariance to the stabilizer. Conversely, transport the chosen output to $gr$ by $g$. Two transports to the same record differ by a stabilizer, proving independence. General diagrams can also have arrows from different records into one common image.

\key{Preparation is a separate requirement. A supplier already holding $x^2=2$ and the desired $z^2=6$ could deliver $(x,z/x)$. Multiplication succeeds perfectly while returning the answer used to prepare its own input.}

\foot{\textbf{Which inputs are allowed?}\enspace \vol{01}{9}{M60.2}, \vol{01}{10}{M60.3} and \vol{01}{45}{M61.5}. Requiring one expression in specified earlier operations adds a condition beyond compatibility.}

\head{tests}{Can every pattern of answers occur?}{04\quad INDEPENDENT FIELD TESTS}
For a scheme $X$ of finite type over a field $K$, define its point spectrum by
\[
          \mathcal P(X)=\{F/K:X(F)\ne\varnothing\}.
\]
The fields retain their identities. Knowing that some quadratic field contains $\sqrt2$ cannot tell us whether $\mathbb Q(\sqrt3)$ does. The following family shows how many distinctions one can encode in field membership alone.

For a prime $p\ge5$ consider the smooth plane curve over $\mathbb Q$
\[
                  C_p:\quad x^p+2y^p+4z^p=0.
\]
Given distinct primes $p_1,\ldots,p_r$ of this kind, ask which of the curves have a point over the same number field $F$. For every subset $I$ of the indices the smallest possible degree producing exactly the affirmative answers $I$ is $\prod_{i\in I}p_i$.

\sub{The degree obstruction}
Normalize the valuation at a place above $2$ to have value group $\mathbb Z$ and put $e=v(2)$. The valuations of the nonzero terms in the equation are congruent to their respective entries in $0,e,2e$ modulo $p$. If $p\nmid e$ they are distinct. A vanishing sum must have at least two terms of smallest valuation. Thus $p\mid e$ at every such place, so $p\mid[F:\mathbb Q]$ by the local degree formula.

\sub{A field attaining the bound}
Adjoin a $p_i$-th root of $-2$ for each $i\in I$. The point with that root as first coordinate and $(y,z)=(1,0)$ proves each requested yes. The degree is at most the product, and divisibility forces equality. The same obstruction excludes every unwanted yes.

\key{For $p_1=5$ and $p_2=7$, the records $00,10,01,11$ cost degrees $1,5,7,35$, respectively. The cost is a minimum over fields that realize the record. The record itself contains no point coordinates.}

\foot{\textbf{Arithmetic example}\enspace \vol{02}{16}{\S5.2 and Proposition 5.6}, collected pp.~239--240. The additional avoidance of a prescribed finite Galois extension in that proposition requires a separate specialization argument.}

\head{pieces}{When a point supplies a construction}{05\quad FIELD TESTS AND LOCAL FORMULAS}
Let $X,Y$ be schemes of finite type over a field $K$. Suppose every extension admitting a point of $X$ also admits a point of $Y$. If we are handed a point of $X$, can we actually use it to construct one of $Y$?

\sub{A finite prescription}
Theorem \vol{02}{18}{M6.1} gives three equivalent conditions. The first two are
\[
 \mathcal P(X)\subseteq\mathcal P(Y),
 \qquad
 Y(\kappa(x))\ne\varnothing\quad\text{for every scheme point }x\in X.
\]
The third asks for a finite partition of $X_{\rm red}$ into reduced locally closed strata, each carrying a $K$-morphism to $Y$.

The first condition supplies the second by testing the canonical point over the residue field $\kappa(x)$. Including the generic points makes the next step possible. On each irreducible component $W$ choose a $K(W)$-point of $Y$. In an affine chart its coordinates are fractions. Clearing their denominators gives a morphism on a dense open in $W$, since the relations hold in the function field. Remove the other components from each such open. These pieces are disjoint. The reduced closed remainder has lower dimension and the same residue fields at its points. Induction finishes the partition.

An $F$-point factors through the stratum containing its image. Under any embedding $F\hookrightarrow F'$ that image stays put. Applying the map on the selected stratum therefore gives a natural rule, proving the first condition as well.

\sub{What if the rule is prescribed?}
For the two functors on $K$-fields one has
\[
 \operatorname{Nat}(X_{\rm fld},Y_{\rm fld})
 \simeq \prod_{x\in |X|}Y(\kappa(x)).
\]
Indeed every input specifies its image $x$ and an embedding $\kappa(x)\hookrightarrow F$. Each factor can be chosen independently. On the affine line over $K$, output $1$ for a transcendental input and $0$ otherwise. This respects embeddings. A finite prescription would equal $1$ on a dense open, which also contains closed points with algebraic coordinates.

A prescribed natural rule has a finite description by strata exactly when it commutes with ultraproducts of fields equipped with input points. Thus the existence of a finite rule and the finiteness of a particular rule have different tests.

\foot{\textbf{Field rules}\enspace See \vol{02}{18}{M6.1}. In \S60.6 of the collected edition, (759) and Theorem 60.12 correspond to \vol{01}{15}{(3.1)} and \vol{01}{16}{Theorem 3.2} in Volume I.}

\head{glue}{Why two formulas can be necessary}{06\quad A PAIR OF CONICS}
Over $\mathbb Q$ consider the projective conics
\[
 D_a:\ x^2+y^2=az^2,\qquad X=D_3\times D_7,\qquad Y=D_{21}.
\]
The product of two sums of squares is a sum of squares. Homogeneous coordinates reveal a difficulty with applying that identity everywhere.

\sub{Two open sets suffice}
For points $[x:y:z]$ and $[u:v:w]$ use the triples
\[
 F_\epsilon=[xu-\epsilon yv:yu+\epsilon xv:zw],
 \qquad \epsilon\in\{1,-1\}.
\]
The sum of the squares of the first two entries is $21(zw)^2$. If both triples vanished, then $xu=yv=yu=xv=0$, impossible for these inputs. Use $F_1$ wherever defined and $F_{-1}$ elsewhere. This is a natural rule on fields. An input over any local $\mathbb Q$-algebra also has an output, since an open containing the image of its closed point suffices.

\sub{Why no single morphism works}
At $p=3,7$ every nonzero sum of two squares in $\mathbb Q_p$ has even valuation, since $-1$ is nonsquare modulo $p$. Thus $Y$ has no point over either field, even at infinity. Yet Hensel lifting gives
\[
 [1:\sqrt{2}:1]\in D_3(\mathbb Q_7),\qquad
 [\sqrt{7}:0:1]\in D_7(\mathbb Q_3).
\]
Neither input alone suffices.

Over an algebraic closure, a morphism $X\to Y$ becomes a map $\mathbb P^1\times\mathbb P^1\to\mathbb P^1$. The pullback of $\mathcal O(1)$ has nonnegative bidegree $(m,n)$ and self-intersection $2mn=0$, since distinct point fibers are disjoint. Degree zero on one ruling forces constancy there. The map factors through one projection, and the factor descends to $\mathbb Q$ by uniqueness. Either choice contradicts the local tests above.

\key{The two opens give the minimum size of a cover by domains of formulas. Agreement on overlaps would glue the formulas into precisely the map just excluded.}

\foot{\textbf{Specialization}\enspace \vol{01}{22}{M60.18} (Volume I, Theorem 3.8, \vol{01}{23}{pp.~22--23}), also proves that no field rule extends naturally when the single ring $\overline{\mathbb Q}[[t]]$ and all compatible maps are added.}

\head{compress}{The dimension of an existence record}{07\quad COMPRESSION INSIDE THE SOURCE}
A point of the affine line may carry a transcendental coordinate. Every field already contains the origin. If we only need to preserve which fields admit a point, we can replace the entire line by that one closed point. Can the smallest realization always be found inside the original scheme?

\sub{The two minima}
For a nonempty finite-type $K$-scheme $X$ and $F\in\mathcal P(X)$ set
\[
 d_X(F)=\min_{\substack{K\subseteq E\subseteq F\\ X(E)\ne\varnothing}}
          \operatorname{trdeg}_K E,
 \qquad d=\max_{F\in\mathcal P(X)}d_X(F).
\]
The residue field of the image of any $F$-point shows that $d_X(F)\le\dim X$. The maximum exists since the possible values are integers in a finite interval.

Theorem \vol{02}{18}{M6.3} produces a closed reduced $Z\subseteq X$ with $\mathcal P(Z)=\mathcal P(X)$ and
\[
 \dim Z=d=\min_{\mathcal P(Y)=\mathcal P(X)}\dim Y,
\]
where $Y$ ranges over all finite-type $K$-schemes. This $d$ is the canonical dimension of the functor recording nonemptiness.

\sub{How to find the subvarieties}
Any candidate $Y$ supplies, for every $F\in\mathcal P(X)$, a residue field of transcendence degree at most $\dim Y$ over which $X$ has a point. Hence $d\le\dim Y$.

For the reverse bound, repeat the induction on \atp{pieces}. At a component $W$ of the current remainder, choose $E\subseteq K(W)$ attaining $d_X(K(W))$. Take an $E$-point of the original $X$. Its image closure has dimension at most $d$ and receives a rational map from $W$. This closure may lie outside $W$. Use the map on a dense open and continue on the remainder. The reduced union of the finitely many image closures works.

\key{For the real conic $x^2+y^2+z^2=0$, the minimum is one. Its function field contains no proper algebraic extension of $\mathbb R$, by geometric integrality, and the conic has no real point.}

\foot{\textbf{Scope}\enspace \vol{02}{18}{M6.2--6.3} allows the witness to change. Descending the given point with its specified coordinates can require a larger field, as the affine line shows.}

\head{arcs}{Can a point follow a prescribed arc?}{08\quad LOCAL TESTS ON SURFACES}
On a smooth projective geometrically integral surface $X/K$ in characteristic zero, consider fibrations over curves, allowing resolution of the rational map to the base. Retain all those with geometrically integral generic fiber of least genus. For one such fibration let $C$ denote its generic curve.

At a closed point $p$ of the base choose a parameter $z$ and an extension $L/\kappa(p)$. For a positive integer $m$ record
\[
 A_m(L)=\{c\in L^\times:C(L((u)))\ne\varnothing
                   \text{ under }z\mapsto cu^m\}.
\]
A further factor with constant term one has a formal $m$th root. Changing $u$ absorbs it. Thus order and leading coefficient suffice in the chosen parameter.

\sub{Why a crossing can miss an order}
On a proper regular model with strict normal crossings, write $z=v\prod_i x_i^{N_i}$ at an $L$-rational center on the special fiber. Here $v$ is a unit and the $x_i$ cut out the branches through the center. Writing $v_0$ for the residue of $v$, the contribution is
\[
 m=\sum_i N_i e_i,\quad e_i\ge1,\qquad
 c\in v_0(L^\times)^{\gcd_i N_i}.
\]
Indeed the branch parameters have positive orders $e_i$. By B\'ezout's identity the products of their leading coefficients raised to the powers $N_i$ range over the indicated subgroup. Conversely one can choose those monomials in local coordinates and absorb the remaining unit. At a crossing of weights $2,3$, the orders $5,7,8$ occur. Order $6$ would omit a branch.

\sub{One period for all minimizing fibrations}
For fixed $X$ over a finitely generated extension of $\mathbb Q$, Theorem A supplies $T,P\ge1$ with $A_{m+P}(L)=A_m(L)$ whenever $m\ge T$, simultaneously for all retained fibrations, centers and extensions. In genus one this uniformity is equivalent to a common bound on geometric fiber multiplicities in the relatively minimal models of all minimizing fibrations. Over the real algebraic numbers uniformity can fail even on a single degree-one del Pezzo surface. For each $n\ge2$ it has a minimizing pencil with a center at which the answer depends on the leading coefficient over some extension exactly at orders divisible by $n$.

\foot{\textbf{Order and direction}\enspace See \vol{03}{288}{M57.2--4}, \vol{03}{313}{Supplement, Theorem A}, \vol{03}{314}{Eq.~(SIII.2)} and \vol{03}{321}{S5.1}. Each pencil in the last example still admits its own eventual period.}

\head{surfaces}{A group law from yes and no answers}{09\quad GENERIC FIELD TESTS}
Can every closed arc give the same answer on a large family of surfaces? For each $n\ge1$, \vol{03}{309}{M57.30} constructs $2^n$ surfaces over $\mathbb Q$ with rational points. They share a minimizing base curve $B$, and all closed arc tests succeed on every row. The base may vary with $n$. It has no nonidentity geometric automorphism, so its identification introduces no ambiguity.

\sub{Change the field of observation}
Write $F=\mathbb Q(B)$. The generic fibers are conics. A conic has a point over $L/F$ exactly when its Brauer class vanishes over $L$. In this construction the classes form a vector space $V\simeq\mathbb F_2^n$ inside the two-torsion of the Brauer group. The rows accepted over $L$ are
\[
 V\cap\ker\bigl(\operatorname{Br}(F)\longrightarrow\operatorname{Br}(L)\bigr).
\]
Every subspace $W\le V$ occurs. Choose a basis of $W$ and take the function field of the product of its conics. For a single conic the kernel is generated by its class. Repeating this computation over the successive function fields kills exactly the span. The empty product gives $F$.

\sub{Erase the names of the fields}
Keep only the family of accepting subsets on the rows. Their intersection identifies $0$. For distinct nonzero $x,y$, intersect every accepting set containing both. The result is their plane
\[
 \{0,x,y,x+y\}.
\]
Thus the fourth row gives their sum. Together with $x+x=0$ this recovers addition without choosing a basis.

\key{For $n=2$, two different lines give the four membership patterns $11,10,01,00$. In general $n$ coordinate hyperplanes identify any row. Even adaptive binary tests need at least $n$ replies in the worst case, since there are $2^n$ possibilities.}

\foot{\textbf{Construction and recovery}\enspace See \vol{03}{309}{M57.30} and \vol{03}{310}{M57.31}--\vol{03}{311}{proof}. A field test here asks about the generic conic. All the surfaces themselves already have rational points.}

\head{affine}{What survives the loss of an origin?}{10\quad SYMMETRIES OF THE ANSWER TABLE}
Translate the space $V$ of \atp{surfaces} by a class $a$ outside it. The construction in \vol{03}{311}{M57.32} chooses $a$ ramified at a rational point of the base so that every class in $U=V+\mathbb F_2a$ still comes from a conic. Retain just the rows in $A=a+V$, with $n=\dim V\ge2$. Closed arc answers now depend on direction, yet each test still gives the same answer across all rows.

The generic accepting sets are precisely
\[
 A\cap W\qquad (W\le U).
\]
Indeed the product construction applies to $U$. The intersections are empty or affine subspaces of $A$, and each affine subspace occurs by taking its linear span in $U$.

\sub{A calculation with three rows}
Intersect all accepting sets containing three distinct rows $x,y,z$. Their affine plane has four points. In any affine coordinates the fourth is
\[
 [x,y,z]=x+y+z.
\]
Changing the origin translates all three terms, hence also the result, by the same amount. If two entries agree, cancel them and return the remaining entry. This defines an intrinsic ternary operation.

\sub{Why a binary operation needs extra data}
All affine transformations preserve the family of answers. They act transitively, so they select no distinguished row. The common fixed points of the transformations fixing two distinct rows are exactly those rows. In coordinates fixing $0,e_1$, a linear map can move any vector outside their span. Consequently an equivariant binary operation must return one of its inputs. Transitivity on ordered distinct pairs forces the same projection throughout, and the diagonal is forced too.

\key{Marking a row $o$ gives the group operation $[x,o,y]$. The number of binary questions needed to identify a row stays at $n$. The change concerns what can be defined from the table alone.}

\foot{\textbf{Affine data}\enspace See \vol{03}{311}{M57.32} and its \vol{03}{312}{proof}. The adjoining \vol{03}{312}{M57.33} relates the accepting sets for finite families of distinct nonsplit conic classes to flats of binary matroids.}

\head{noise}{What does an unreliable field test cost?}{11\quad GENERIC CONICS WITH FALSE REPLIES}
Take a fixed finite family $S$ of at least three smooth conics with distinct Brauer classes over a common field of characteristic zero. One row is unknown. A call selects an extension field. Encode its reply by zero if the conic has a point there and by one otherwise. The price is one per bit, however complicated the field. At most $e$ bits may be false, repeated questions are allowed and the objective is deterministic identification in the worst case.

\sub{A common adaptive slope}
Write $Q_e$ for the optimal adaptive cost. Theorem \vol{08}{545}{M90.4} gives $Q_e=3e+O_S(1)$. To see where three enters, consider the finite set of cuts of $S$ supplied by the fields. By the decision formula of \cite[Theorem 117.4]{O}, the coefficient is the largest $s=\sum_{x\in S}w_x$ with $0\le w_x\le1$ and with at least one side of each cut of weight at most one. Three unit weights always qualify.

Suppose $s>3$. Let $V$ be the binary span of the classes. For each $q\in V^*$ we can test $q(x)=0$ by using conics spanning the part of $S$ in its kernel, as on \atp{surfaces}. The reply on row $x$ is then $q(x)$. Choose its weighted majority value $z_q$. The dissenting rows have weight at most one. For $q,r,q+r$ the total dissent is at most three, so some row agrees with all three. Hence
\[
                  z_{q+r}=z_q+z_r,\qquad z_q=q(a)
                  \quad\text{for some }a\in V.
\]
Averaging dissent over all $q$ gives $(s-w_a)/2\le1$, taking $w_a=0$ outside $S$. Since $w_a\le1$, this contradicts $s>3$.

For the full linear and affine families of size $N=2^n$, $n\ge2$, a list fixed in advance has limiting cost $4-4/N$ per error by \vol{08}{546}{M90.5}. As the family grows, feedback saves nearly one call per error in the leading term.

\key{A single bit still answers only an existence question. The known list of possibilities and the supply of common test fields are what make it possible to identify a row from such bits.}

\foot{\textbf{Inputs to the proof}\enspace \vol{08}{545}{M90.4 and (1147)} use the adaptive search theorem of \cite{O}. The calculation here evaluates that formula. The weight bound alone does not construct the adaptive strategy.}

\head{missing}{The price of a missing hyperplane}{12\quad A FIXED LIST OF TESTS}
Use the full linear family of \atp{surfaces}, or choose coordinates on the affine family of \atp{affine}. Let $V=\mathbb F_2^n$, $N=2^n$, $n\ge2$. A hyperplane question returns one bit $q(x)$ up to complementation, with $0\ne q\in V^*$. Allow only a spanning proper subset $P\subsetneq V^*\setminus\{0\}$. Assign nonnegative weights $m_q$ to its questions, zero elsewhere, including $m_0=0$. Define
\[
 M=\sum_q m_q,\qquad t(v)=\sum_{q:q(v)=1}m_q.
\]
Two rows differing by $v$ are separated with weight $t(v)$. We require $t(v)\ge D$ for every $v\ne0$, where $D>0$.

\key{\textbf{Proposition A.} Every such design has $M\ge2D$. With real weights, equality is possible exactly when $P$ contains all of $C(a)=\{q:q(a)=1\}$ for some $a\ne0$.}

\textbf{Proof.} Choose an omitted nonzero $h$. On the affine half $h(v)=1$, each available $q$ takes the value one exactly half the time, since $q$ and $h$ are independent. The average of $t$ there is $M/2$, proving the bound.

For equality put $A(v)=\sum_q m_q(-1)^{q(v)}=M-2t(v)$. Then $A(v)\le0$ for $v\ne0$. For every missing $h$ the average argument forces $A(v)=0$ wherever $h(v)=1$. By character orthogonality $\sum_v A(v)=Nm_0=0$, whereas $A(0)=M$. Some $a\ne0$ therefore has $A(a)<0$, and no missing form takes value one there. Thus $C(a)\subseteq P$.

Conversely give each of the $N/2$ forms in $C(a)$ weight $4D/N$. At $a$ they all separate, and at every other nonzero vector exactly half separate. This proves the assertion. \hfill$\square$

\sub{All designs attaining the bound}
For $a\ne0$ set $b_a=-A(a)/M$. At equality these numbers are nonnegative, sum to one and vanish unless $C(a)\subseteq P$. Character inversion gives
\[
 m_q=\frac1N\sum_{v\in V}A(v)(-1)^{q(v)}
     =\frac{4D}{N}\sum_{a:q(a)=1}b_a .
\]
Thus all designs of weight $2D$ are mixtures of the uniform designs just constructed. Conversely each such mixture keeps every separation at least $D$.

\foot{\textbf{Deduction for this survey}\enspace The test family comes from \vol{03}{310}{M57.31} and \vol{08}{547}{M90.6}. Real weights describe a relaxation. An actual fixed list requires integer multiplicities, as on \atp{compare}.}

\head{compare}{Which questions earn their place?}{13\quad FEEDBACK AND FIXED LISTS}
For a fixed list with at most $e$ false replies and at most $u$ marked erasures the required distance is $D=2e+u+1$. Indeed erasures can hide $u$ differences and the two candidate truths can divide another $2e$ between them. Each form is repeated an integer number of times.

\sub{The smallest menus giving adaptive slope three}
In the hyperplane model, \vol{08}{547}{M90.6} characterizes slope three with substitutions alone. Some $a\ne0$ must have $C(a)\subseteq P$, and the forms in $P$ vanishing at $a$ must have rank at least $n-2$. Together the conditions suffice. The smallest size is $N/2+n-2$.

Suppose $n\ge3$ and the menu has that minimum size and slope. It contains just $n-2$ forms outside $C(a)$. The missing nonzero forms span $a^\perp$, since their number $N/2-1-(n-2)$ exceeds $N/4-1$, the largest possible count in a proper subspace of $a^\perp$.

\sub{The equality case for a fixed list}
In the proof on \atp{missing}, equality forces $A(v)=0$ off $\{0,a\}$ and $A(a)=-M$. Inverting the character sum gives
\[
 m_q=N^{-1}\sum_{v\in V} A(v)(-1)^{q(v)}
     =\frac{M}{N}\big(1-(-1)^{q(a)}\big).
\]
Thus a fixed list of length $2D$ exists exactly when $N/4$ divides $D$. It uses each form of $C(a)$ equally and omits the $n-2$ additional forms required by the adaptive criterion.

\key{\textbf{Sixteen rows.} For $n=4$, $e=3$ and $u=1$ the distance is eight. The ten-question menu needs sixteen calls, two for each of eight forms. With all fifteen forms, one call each gives distance eight. It is optimal since summing $t(v)$ over $v\ne0$ gives $NM/2\ge(N-1)D$.}

\foot{\textbf{Scope}\enspace For unrestricted test sets the menu problem changes. \vol{08}{548}{M90.7} gives menus of size $O(n)$ for adaptive slope three. The finite counts here refer only to fixed lists of hyperplane questions.}

\head{degree}{A degree with no effective representative}{14\quad ARITHMETIC OF POINTS}
A number field giving a point is one kind of witness. A collection of closed points with nonnegative multiplicities is another. For a variety $X/\mathbb Q$ write
\[
 \mathcal D(X)=\left\{\sum_i a_i[\kappa(P_i):\mathbb Q]:
   a_i\in\mathbb Z_{\ge0},\quad P_i\text{ closed in }X\right\}.
\]
This monoid records effective zero-cycle degrees. Allowing integral coefficients gives a subgroup of $\mathbb Z$ with positive generator $\operatorname{ind}(X)$ for nonempty $X$. Subtraction changes what can be produced.

\sub{Five factors and a first failure}
Take five smooth projective geometrically integral curves over $\mathbb Q$, each with a marked closed point of degree two. Multiplying the marks gives an effective cycle of degree $32$ on their product $X$. For each odd $t\ge1$, \vol{04}{358}{Theorem S62.1} constructs such curves with index $2^j$ on every proper nonempty subproduct of $j$ factors. On the full product,
\[
          \mathcal D(X)=\langle 32,16t\rangle,\qquad
          \operatorname{ind}(X)=16 .
\]
For $t=3$ the effective degrees are $0,32,48,64,80,\ldots$. The signed difference $48-32$ realizes $16$. No effective cycle has that degree. A point over a degree-sixteen extension would supply such a cycle by pushforward, so it too is excluded.

\begin{center}
\begin{tikzpicture}[x=1.41cm,y=.7cm,font=\small]
\draw[slate,-Stealth](-.22,0)--(6.6,0);
\foreach \x/\y in {0/0,1/16,2/32,3/48,4/64,5/80,6/96}{
\node[below]at(\x,-.12){$\y$};\fill[blue](\x,0)circle(2.6pt);}
\draw[fill=white,accent,line width=1pt](1,0)circle(3pt);
\node[accent,above] at (1,.13){signed only};
\end{tikzpicture}
\end{center}
Membership of a sum in $\mathcal D(X)$ need not supply one closed point of that degree. The theorem separately supplies a closed point of degree $16t$.

\sub{What remains unsettled}
Can the index be $32$ when the quadratic marks avoid the two exceptional patterns over $\mathbb Q_2$ in \vol{04}{354}{(SIV.2)}? By \vol{05}{17}{S64.7} this requires that for every field in the prescribed test families at least one curve have no point on its degree-one Picard variety over that field. The curve may depend on the field.

\foot{\textbf{Sources}\enspace \vol{04}{358}{Volume IV, S62.1}, \vol{05}{17}{Volume V, S64.7} and \gd{28}{guide, p.~28}. The example uses the stated construction. The calculation with degrees requires no conditional rank input from the subsequent descent.}

\head{local}{What a local length can control}{15\quad LOCAL MULTIPLICITY}
Two systems of equations may have the same point as their only solution. Even their multiplicities there can agree while the numbers of independent local conditions differ. To see what a fixed amount of local information buys, let $(A,\mathfrak m)$ be a Noetherian local ring of dimension $n\ge1$ and let $I$ be $\mathfrak m$-primary. Write
\[
 L=\ell_A(A/I),\qquad e(I)=\lim_{r\to\infty}
 \frac{n!\,\ell_A(A/I^r)}{r^n},\qquad e(A)=e(\mathfrak m).
\]
The colength $L$ measures the first quotient. The Hilbert--Samuel multiplicity $e(I)$ measures growth through all the powers. Theorem M40.1 gives the sharp normalized Lech inequality \cite{Lech},
\[
 t(t+1)\cdots(t+n-1)\le n!L,\qquad t=(e(I)/e(A))^{1/n}.
\]
This also answers Question 1.1 of Huneke, Smirnov and Validashti \cite{HSV} in the affirmative. Indeed, writing $P_n(t)=\prod_{i=0}^{n-1}(t+i)$ and $c=e(A)\ge1$, each factor gives $c^{1/n}t+i\le c^{1/n}(t+i)$. Hence $P_n(e(I)^{1/n})\le cP_n(t)\le n!cL$.

In a regular local ring $e(A)=1$ and the theorem identifies the equality cases as the ideals $\mathfrak m^s$ with $s\ge1$. We can check equality for these powers directly. The associated graded ring is polynomial, so counting monomials of degree below $s$ gives $L=\binom{s+n-1}{n}$. Replacing $s$ by $sr$ gives $e(\mathfrak m^s)=s^n$.

\sub{Two ideals at the origin}
In $k[[x,y]]$ the quotient by $\mathfrak m^2$ has basis $1,x,y$. For $J=(x^2,y^2)$ the monomial $xy$ survives as well. A monomial $x^a y^b$ survives modulo $J^r$ exactly when $\lfloor a/2\rfloor+\lfloor b/2\rfloor<r$. Counting the four parity choices gives
\[
 \ell(A/J^r)=4\binom{r+1}{2},\qquad e(J)=4=e(\mathfrak m^2).
\]
The left side of the inequality equals six for both ideals. The right side rises from six to eight. Knowing the multiplicity alone loses the distinction between the two quotients.

\key{Fixing an ideal matters. When a system can choose its ideal from a family, the dimension of that family enters the cost of imposing the equations together.}

\foot{See \vol{07}{93}{M40.1} for the bound, \vol{07}{100}{S66.1} for the role of normalization at singular points and \vol{07}{104}{M41} for the dimension of families of integrally closed ideals.}

\head{history}{Does a coherent history occur?}{16\quad FINITE OBSERVATIONS}
Start with the empty set and repeatedly take a singleton. In the membership graph the resulting chains eventually look like a loop at any fixed depth. Yet no hereditarily finite set has the full history of that loop. Each chain ends.

For a directed graph on $X$, let $N(x)$ be the set of successors of $x$. Define the formal types and observations by
\[
 T_0=\{*\},\quad T_{h+1}=\mathcal P(T_h),\qquad
 \tau_0(x)=*,\quad \tau_{h+1}(x)=\tau_h[N(x)] .
\]
Brackets denote direct image. Truncation forgets one level, first by the unique map to $T_0$ and thereafter by direct image. A history $z_h\in T_h$ is coherent if every truncation gives the preceding term. Assume the observations separate vertices, so two distinct vertices differ at some finite depth.

\sub{A criterion using finite proposals}
At $x$ take its row $N(x)$ or any existing finite row, discard any entries and add at most one vertex. Call the proposed set $F(x)$. Require the guard
\[
 \tau_h(x)=\tau_h(y)\ \Longrightarrow\ \tau_h[F(x)]=\tau_h[F(y)]
 \qquad(h\ge0).
\]
Theorem M88.1 says every coherent history occurs exactly when every such instruction with finite outputs has a stationary vertex, one satisfying $\tau_{h+1}(x)=\tau_h[F(x)]$ at all depths.

Stationarity rules out an empty graph. Constant proposals first supply the empty row and then every finite row by adjoining one vertex at a time. A finite row is determined by its projections. For any vertex outside it, take the largest of the finitely many depths needed to separate that vertex from its members. Conversely each member of the finite row must occur, since its projection can be distinguished from the other members. Thus every finite type occurs by induction.

If a coherent history $z$ is missing, let $n(x)$ be the first depth where $x$ disagrees with $z$. Return a fixed finite row realizing $z_{n(x)}$ at that depth. This corrects the first disagreement, precluding stationarity. The guard holds since a disagreement beyond depth $h$ always gives proposed projection $z_{h+1}$.

Conversely suppose all coherent histories occur. Start at $z_0=*$ and set $z_{h+1}=\tau_h[F(x)]$ using any $x$ of type $z_h$. Every finite type extends to a history because the truncations are onto. The guard makes each step independent of the choice. Truncating gives $z_h$ by induction, so a vertex realizing the resulting history is stationary.

\foot{\vol{09}{33}{M88} and \vol{09}{34}{Theorem 88.1}. The correcting instruction can use the entire missing history as a parameter, even though each output is finite.}

\head{rows}{Which Boolean rules force finite rows?}{17\quad INTERNAL REPRESENTATION}
The preceding argument used constant proposals to obtain all finite rows. Can a single local operation already ensure that much? On a nonempty directed graph with loops allowed, choose any three vertices $x,y,u$ independently, allowing repetitions. Put $A=N(x)$ and $B=N(y)$. Require a vertex with row
\[
                   f(A,B\cup\{u\}),
\]
where a Boolean function $f$ acts on membership bits. The intermediate set $B\cup\{u\}$ need not already occur.

\sub{A classification from two one-point tests}
On one vertex the second bit is always one. To exclude both possible graphs one needs $f(0,1)=1$ and $f(1,1)=0$. The two free bits give four operations on inputs $A,C$,
\[
 C\setminus A,\qquad A\mathbin{\triangle} C,\qquad
 X\setminus(A\cap C),\qquad X\setminus A .
\]
The first three force every finite subset of $X$ to occur as a row. Complement alone permits two vertices whose rows are $\varnothing$ and $X$.

For difference, some row $A$ must be nonempty, since otherwise the rule would supply a singleton. Choose $u\in A$ and use $A$ twice. The output is empty. With that row in the first slot we can now adjoin $u$ to any row. Iteration gives the claim. Symmetric difference similarly supplies the empty row and then toggles individual vertices. The third operation gives complementation by setting $x=y$, hence also intersection with the proposal. If the empty row is missing, a row and its complement are both nonempty. Intersect them, choosing $u$ in the second row. This supplies the empty row and then $X$. Intersecting with $X$ gives any proposal.

\key{Tie $u$ to $y$. On two vertices pointing only to each other the proposal is always full. All three operations now give complementation and the empty row never appears.}

\foot{\vol{10}{198}{M309.1} gives the classification. See \vol{10}{199}{M309.2} and \vol{10}{200}{M309.3 on tied inputs}. A forced collection of finite rows can still omit an infinite set.}

\head{first}{What forces a first distinction?}{18\quad EMPTY COVERS AND SYMMETRY}
Allow $X$ to be empty. Let $\mathcal U$ be a family of reports containing $\varnothing$, with union $X$. Write $x\preceq y$ if every report containing $x$ contains $y$. Equal profiles are identified by mutual comparison. For $A=\varnothing$ or $A=\{a\}$ form
\[
 B(A)=\bigcup\{U\in\mathcal U:U\cap A=\varnothing\}.
\]
Suppose whenever a subfamily covers $B(A)$, one member already covers it. Include the empty subfamily. Then $B(A)$ cannot be empty. Its defining cover shows that $B(A)$ itself is a report.

\sub{The first profile and its successors}
All reports failing to contain $B(A)$ together miss some $x\in B(A)$. Thus every report containing $x$ contains the whole residual region. Since $B(A)$ itself contains $x$, we obtain
\[
                    B(A)=\{y:x\preceq y\}.
\]
Starting with $A=\varnothing$ gives a least profile. Withdraw a representative $a$ of that profile. The residual $B(\{a\})$ removes exactly the points below or equivalent to $a$. Repeating with the next least profile gives a canonical sequence ordered like the natural numbers. Excluding empty covers would let even a singleton pass every comparison.

\sub{Can a rule choose a representative?}
A separate example places an integer chain below two incomparable supplied points $x,y$. On each finite interval $[-j,j]$ the greatest common lower bound is $j$. In the union every integer remains a candidate. Translation fixes $x,y$ and moves all candidates. An invariant probability law on the candidates would assign each integer the same mass, necessarily zero. Countable additivity rules out such a law.

\foot{For the profile argument see \vol{11}{15}{M422.1} and \vol{11}{16}{M422.3}. The chain is the elementary case of the extension in \vol{11}{306}{M525.1} and \vol{11}{307}{Corollary 525.3}.}

\head{service}{The price of remembering one use}{19\quad REVERSIBLE SERVICE}
A record can constrain the mechanism that produces it. At each step a finite device combines its resident state with a letter. A permutation
\[
 S\times\{0,x,y\}\longrightarrow S\times\{0,x,y\},
 \qquad (s,a)\longmapsto(s',c)
\]
returns a receipt $c$. The next input is freely chosen. At an opening, requesting $x$ or $y$ gives an early use. A blank $0$ makes a delivery and moves the device into a waiting state. Blanks can then continue indefinitely with blank receipts. A request while waiting gives a late use.

After a use the first $H\ge1$ resident readings, including the result, must display the prescribed marking $E_x,E_y,L_x$ or $L_y$. The intervening $H-1$ inputs are echoed. All inputs remain possible, but none authorizes another use until reopening. Every continuation must reach it. At that opening the resident state alone must report the preceding use before any new letter arrives.

Openings are recognizable from the resident state. Count the states reachable from the allowed first openings under all input words. This set is closed under every letter, so the finite permutation restricts to its product with the alphabet.

\sub{Why eight receipts must change}
Count an exception once for each pair of an opening or waiting state and a request whose receipt differs from that request. Write $g$ for the number of reachable openings. Reversibility gives three incoming rows per state, with distinct receipts. Blank waiting permutes the waiting states and leaves two slots per state for the $g$ deliveries. Hence there are $g/2$ waits.

Return paths for distinct use types cannot meet. Identical future letters would force identical reports. Each of the four return graphs is acyclic since a cycle could postpone reopening forever. A source receives three requests of the same type. Only one of the distinct receipts echoes that request.

\key{Theorem M718.7 attains eight exceptions with six openings. Two report positions, each with $q$ possible symbols, may start with arbitrary values. In a second experiment, feed each receipt back as the next input. The construction then visits all eighteen opening--letter pairs in one cycle.}

\foot{The six markings appear in \vol{12}{112}{M609}. See \vol{12}{426}{M708} for the repeated experiment and \vol{12}{464}{M718.7} through \vol{12}{466}{its construction} for the resident report and delay bounds.}

\head{count}{How many states must a history occupy?}{20\quad BALANCE OF RETURN PATHS}
Require an opening to report the last $m\ge1$ uses in order once that many have occurred. Every reachable state can be visited after the obligation has taken effect. Each component of the reachable transition graph contains a first opening and has equal incoming and outgoing degrees. Repeat an Euler circuit from that opening $m$ times before following the desired path.

Write $G_j(w)$ for the number of openings whose reported history ends in the word $w$ of length $j\le m$, starting with $G_0(\varnothing)=g$. A return state determines its last $j$ uses by the common continuation argument on \atp{service}. A waiting state determines the preceding $j-1$ uses by prescribing a common immediate request and continuation.

\sub{Counting the incoming slots}
Blank waits preserve each suffix $u$ of length $j-1$. Thus $G_{j-1}(u)/2$ waits carry it. Balance incoming requests against exits in the return graph for $ua$. Internal transitions cancel, and each opening receives three exits. Therefore
\[
 3G_j(ua)=
 \begin{cases}
 G_{j-1}(u)& a=E_x,E_y,\\
 G_{j-1}(u)/2& a=L_x,L_y .
 \end{cases}
\]
A word of length $m$ with $e$ early uses occupies $g/(3^e6^{m-e})$ openings. An all-late word forces divisibility. Each word also requires its own acyclic return graph with a source costing two exceptions. Writing $b$ for their total cost gives
\[
                        6^m\mid g,\qquad b\ge 2\cdot4^m .
\]

\sub{Why sixteen reports require at least 36 openings}
At the smallest candidate $g=36$, the balance equation fixes the entire allocation.\par
\begingroup\smalltab
\begin{tabularx}{\linewidth}{@{}Yrrr@{}}
\toprule
\textbf{Order of the two uses}&\textbf{Words}&\textbf{Openings per word}&\textbf{Total}\\\midrule
Early, early&4&4&16\\
One early, one late&8&2&16\\
Late, late&4&1&4\\\midrule
All words&16&&36\\\bottomrule
\end{tabularx}\par\endgroup

The count does not decide whether a device can attain $g=36$ and $b=32$ together under the additional feedback requirement on \atp{problems}.

\foot{See \vol{12}{470}{M720.2} and \vol{12}{471}{Question 720.1}. These are counts of resident states. The argument needs arbitrary future letters and gives no frequency law for a user's choices.}

\head{problems}{Which tests would settle the question?}{21\quad OPEN PROBLEMS}
\sub{Is there a least amount of usable information?}
For the conics $D_3,D_7$ on \atp{glue}, let $\rho_a$ rotate the first two homogeneous coordinates by a quarter turn. Among subgroups of the product of the two signed permutation groups, \vol{01}{58}{M61.25} gives two incomparable maximal groups that may be forgotten while preserving a field rule,
\[
 \langle(\rho_3,\rho_7)\rangle,\qquad
 \langle(\rho_3,\rho_7^{-1})\rangle .
\]
Forgetting either group is possible. Forgetting both at once would lose too much. Under what conditions does a least sufficient quotient exist, and can its input be prepared without the desired output? Both questions must be asked of the same quotient.

\sub{Do number fields alone determine the curve?}
Let $C,D$ be smooth projective geometrically integral curves of genus at least two over a number field $K$, with neither curve having a $K$-point. If $\mathcal P(C)=\mathcal P(D)$ on \emph{all} extensions then $C\simeq_K D$ by \vol{02}{38}{M9.2}. Indeed testing $K(C)$ and $K(D)$ gives maps in both directions. They extend by properness and smoothness, and cannot be constant because that would give rational points. Riemann--Hurwitz in both directions forces both degrees to be one.

Does agreement on all finite extensions of $K$ suffice? The two tests just used have transcendence degree one. Dropping them removes precisely the inputs from which the proof obtains its maps.

\sub{Can the apparatus attain both bounds?}
The lower bounds on \atp{count} use arbitrary independent inputs. Question 720.1 imposes a second test on the same device. When every receipt becomes the next input, a single productive cycle must contain every permitted common start paired with each letter. For a history of two uses, can one attain $36$ openings and $32$ exceptional request rows while meeting both tests? The sixteen multiplicities are forced. They leave undecided how the return paths must connect.

\key{The long-term goal is a criterion for deciding when a record sufficient for an answer can also be produced, stored and used under the same rules. Each of these steps needs an explicit hypothesis on the permitted operations.}

\foot{\textbf{Status}\enspace See \gd{27}{M721, guide pp.~27--38} and \vol{12}{471}{Question 720.1}. Open here means unresolved in this edition. No priority claim about the wider literature is made.}

\head{atlas}{Where to find the arguments}{22\quad SOURCE GUIDE}
The \href{\site}{edition archive} provides the collected text, twelve reading volumes and a searchable index. M refers to the main sequence, S to the supplement. The Roman numerals below open the volume PDFs. The last column gives pages of this article.

\begingroup\smalltab\renewcommand{\arraystretch}{1.46}
\begin{tabularx}{\linewidth}{@{}lYp{.332\linewidth}l@{}}
\toprule
\textbf{Vol.}&\textbf{Research theme}&\textbf{Entry points}&\textbf{Here}\\\midrule
\vol{01}{1}{I}&Natural rules and observed inputs&\vol{01}{9}{M60.2}, \vol{01}{22}{M60.18}, \vol{01}{58}{M61.25}&3--4, 7, 22\\
\vol{02}{1}{II}&Spectra and compression&\vol{02}{16}{M5.6}, \vol{02}{18}{M6.1--3}, \vol{02}{38}{M9.2}&5--6, 8\\
\vol{03}{1}{III}&Fibrations and local variation&\vol{03}{309}{M57.30}--\vol{03}{312}{33}, \vol{03}{313}{Theorem A}&9--11\\
\vol{04}{1}{IV}&Degrees and cycles&\vol{04}{358}{S62.1, marked curves}&15\\
\vol{05}{1}{V}&Descent on five curves&\vol{05}{17}{S64.7, persistence}&15\\
\vol{06}{1}{VI}&Conditional dimension and point fields&\vol{06}{8}{S55}, \gd{28}{S64, guide p.~28}&15, 23\\
\vol{07}{1}{VII}&Local multiplicity and stability&\vol{07}{93}{M40.1}, \vol{07}{100}{S66.1}&16\\
\vol{08}{1}{VIII}&Observation and laws&\vol{08}{545}{M90.4}--\vol{08}{548}{7}&12--14\\
\vol{09}{1}{IX}&Histories and collections&\vol{09}{34}{M88.1, stationarity}&17\\
\vol{10}{1}{X}&Local rules and recovery&\vol{10}{198}{M309.1, finite rows}&18\\
\vol{11}{1}{XI}&Initial distinctions and supply&\vol{11}{15}{M422}, \vol{11}{307}{M525.3}&19\\
\vol{12}{1}{XII}&Reversible service&\vol{12}{426}{M708}, \vol{12}{464}{M718.7}, \vol{12}{470}{M720}&20--22\\
\bottomrule
\end{tabularx}\par\endgroup

\sub{Two numbering cautions}
Volume I uses local numbers. Its \vol{01}{82}{concordance} matches M60.2, M60.12 and M60.18 to Proposition 2.2 and Theorems 3.2 and 3.8. The corresponding pages in the collected PDF are 1381, 1386 and 1392. M61.25 is \vol{01}{58}{Theorem 5.25} in Volume I.

State the kind of result as well as its number. \vol{05}{496}{Lemma S64.414} in Volume V and \vol{06}{35}{subsection S64.414} in Volume VI concern different arguments. The latter starts a separate descent. Its calculation cannot discharge the auxiliary finiteness hypothesis in the former line of work.

\sub{A related test of dimension}
In Volume VI, \vol{06}{8}{S55} gives nested splitting conditions, from a torsor of order four and its double, of individual and joint dimension one. Equal dimensions do not guarantee that the two conditions hold over exactly the same fields.

\foot{\textbf{Other routes}\enspace The \ov{1}{seven-page overview} introduces the examples. The \gd{41}{guide's concordance} and the \href{\site}{index} complement the 5,291-page collected PDF. An entry point may cover only one part of the proof.}

\head{reading}{Related work and references}{23\quad LITERATURE AND SCOPE}
A morphism provides a rule on points over every test scheme. Restricting the tests to fields allows separate choices at different scheme points. The generic-point argument on \atp{pieces} uses the extension of rational maps on open sets \cite{Stacks}. The dimension on \atp{compress} concerns the existence of \emph{some} point, as in canonical dimension \cite{Karpenko}.

The generic conic calculation uses a Brauer kernel \cite{Amitsur}. The comparison of arc tests in M57.28 of \cite{E} also uses a local-to-global theorem of Harari and Szamuely \cite{HS}. The finite argument on \atp{missing} starts after the geometric tests have been identified. It counts question multiplicities using the same distance principle as in binary coding \cite{Plotkin}.

\sub{References}
\begingroup\fontsize{10.35}{12.65}\selectfont
\renewcommand{\section}[2]{}
\endgroup

\foot{\textbf{Preparation and scope}\enspace OpenAI ChatGPT was used extensively in drafting and revising this survey, developing and checking examples and deductions, and preparing the figures and \LaTeX{} source. The cited constructions are reported under their hypotheses. This survey does not independently verify all twelve volumes.}
\label{lastpage}
\end{document}